\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Bell pairs from one absolutely maximally entangled state by regrouping its registers},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F_q}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\GHZ}{\mathrm{GHZ}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\pairs}{\mathcal P}
\newcommand{\im}{\operatorname{im}}

\begin{document}
\title[Bell pairs by regrouping registers]{Bell pairs from one absolutely maximally entangled state by regrouping its registers}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 28, 2026}
\thanks{\textbf{AI disclosure.} AI systems developed the mathematical arguments and wrote the proofs and source under the contributor's supervision.
OpenAI Codex prepared the initial code-state analysis and constructions, developed the regrouping and polynomial arguments, wrote the manuscript, checked the literature and supplied finite tests and a partial Lean verification.
The proofs have not been independently refereed.}

\begin{abstract}
    Let $q=6m+1$ be a prime power.
    A single absolutely maximally entangled state on $6m$ registers of dimension $q$ realizes every integer from zero to $m$ as the exact number of $q$-dimensional Bell pairs recoverable after the loss of any one of three equal laboratories.
    Only the assignment of the registers to the laboratories changes.
    The state is the uniform superposition of evaluations of polynomials of degree less than $3m$ at the nonzero field elements.
    For three sets of evaluation points the yield is the least degree of a polynomial relation among their vanishing polynomials.
    Starting at any assignment of yield zero, every reassignment of $r\le m$ registers has yield exactly $r$.
    We also give a selection rule for transfers in arbitrary linear maximum distance separable codes and determine the optimal fidelity on any number of copies.
\end{abstract}
\maketitle

\section{The same state in three laboratories}

Suppose that six registers, each with seven levels, carry the state
$$
    7^{-3/2}\sum_{a,b,c\in\mathbb F_7}
        \bigotimes_{x=1}^{6}\ket{a+bx+cx^2}.
$$
Give the registers to three laboratories, two to each.
If the allocation is the first row of the table below, losing one laboratory leaves the other two with a separable state.
In the second row they can recover a seven-dimensional Bell pair with certainty.
This holds whichever laboratory is lost.
$$
    \begin{array}{c|ccc}
        & A & B & C\\ \hline
        \text{first} & \{1,3\} & \{2,5\} & \{6,4\}\\
        \text{second}& \{6,2\} & \{1,4\} & \{5,3\}
    \end{array}
$$
In either experiment any three individual registers have the maximally mixed joint state.

We consider pure states on $6m$ registers of dimension $q$, where $m\ge1$.
A state is \emph{absolutely maximally entangled} (AME) if every choice of $3m$ registers has maximally mixed reduction.
A balanced allocation assigns $2m$ registers to each of three labelled laboratories $A,B,C$.
A laboratory disappears by partial trace before any processing or communication.
The two survivors know the allocation and may use joint operations within each laboratory and classical communication between them (LOCC), without other shared entanglement.
The yield is the largest number of exact copies of
$$
    \Phi_q=q^{-1/2}\sum_{x\in\F}\ket{x,x}
$$
they can obtain deterministically from one copy of the remaining state.
We take $q$ to be a prime power whenever we use field labels.
The yield in our constructions is independent of which laboratory disappears.

\begin{theorem}\label{thm:fixed}
    Suppose that $q=6m+1$ is a prime power.
    Fix an ordering of $\F^*$ and the single state
    \begin{equation}\label{eq:fixed}
        \ket{\Psi}=q^{-3m/2}
        \sum_{\substack{P\in\F[T]\\ \deg P<3m}}
            \bigotimes_{x\in\F^*}\ket{P(x)} .
    \end{equation}
    This is an AME state of minimum support.
    For each $k=0,\ldots,m$ there is a balanced allocation with yield $k$ after the loss of any one laboratory.
    In that allocation the remaining state is locally unitarily equivalent to $k$ Bell pairs tensored with a separable state.
    For $n\ge1$ copies and a target of $\ell\ge0$ pairs the optimal squared fidelity is
    \begin{equation}\label{eq:fidelity}
        \min\{1,q^{nk-\ell}\},
    \end{equation}
    even if one may condition on success of positive probability.
    The upper endpoint $m$ is optimal even for deterministic distillation with asymptotically vanishing error from arbitrary AME states of these dimensions.
\end{theorem}

For example, one can take $q=7^d$ for any $d\ge1$.
The allocation is chosen before the loss.
Moving a register between laboratories is not an allowed step of the subsequent LOCC protocol.
In fact no change of the state in \eqref{eq:fixed} is needed, even by a permutation of its factors.

Here is the local rule behind the construction.
For a set $S\subset\F$ of $6m$ elements use the same evaluation state with $S$ in place of $\F^*$.
Write $X=(X_A,X_B,X_C)$ for its three blocks of labels and $k(X)$ for the yield.
For a second triple $Y$, possibly on a different set, put
$$
    d(X,Y)=\sum_{i=A,B,C}|Y_i\setminus X_i|.
$$
Each block still has size $2m$ and the three blocks of each triple are disjoint.
On a fixed set $d$ counts registers with a different owner.
Exchanging two registers in different blocks costs two.

\begin{theorem}\label{thm:local}
    Put $f_i(T)=\prod_{x\in X_i}(T-x)$.
    The yield $k(X)$ is the least possible value of $\max_i\deg h_i$ among nonzero triples in $\F[T]^3$ satisfying
    \begin{equation}\label{eq:rel}
        h_A f_A+h_B f_B+h_C f_C=0 .
    \end{equation}
    In particular, $k(X)=0$ exactly when the three $f_i$ lie in a two-dimensional linear space.
    For any two triples one has
    $|k(Y)-k(X)|\le d(X,Y)$.
    If $k(X)=0$ and $d(X,Y)\le m$, then
    \begin{equation}\label{eq:local}
        k(Y)=d(X,Y).
    \end{equation}
\end{theorem}

Consequently, starting at zero yield on a fixed set, each yield from $2$ to $m$ can be reached with the smallest possible number of transfers by a single cycle.
Yield one is different.
A balanced allocation cannot change the owner of just one register.
By \eqref{eq:local} an allocation of yield one must therefore be at distance at least $m+1$ from every allocation of yield zero on the same set.
In the proof of Theorem~\ref{thm:fixed} we use a translation of evaluation points to reach this value.

\subsection*{Related work}
The connection of AME states of minimum support with maximum distance separable (MDS) codes is classical in this setting \cite[Sec.~IV]{Go}.
Local equivalence and phase deformations of AME states have been studied, for example, in \cite{Bu,Ra}.
Our question keeps the physical register labels and varies their grouping.
It makes no assertion of inequivalence up to permutations of the registers.

The three-party stabilizer normal form is due to Bravyi, Fattal and Gottesman for qubits \cite[Sec.~VI]{BFG}.
See Looi and Griffiths \cite[Theorem~7]{LG} for prime and squarefree local dimensions and Nezami and Walter \cite[eqs.~(3), (5)]{NW} for the relation to the third moment of a partial transpose.
Akella \cite{Ak} studies tripartite entanglement in networks built from six-qubit AME tensors.
The contrast between two GHZ states and a triangle of Bell pairs is already familiar.
Related separations for tensor prices, filtering and preparation costs appear in \cite{DiFour,Su}.
We give the decomposition directly for linear code states so as to identify the relevant multiplicity over the field of the code.

Intersections of column spans are central to higher order MDS codes \cite{BGM1,BGM2}.
The block rank identity used below is a special case of \cite[Proposition~4.6]{BGM2}.
The degree of a shortest relation also has a classical interpretation through syzygies of binary forms \cite{Te}.
We use these facts to measure the effect of reallocating registers, obtain an exact rule for simultaneous changes of the three blocks, and realize the full range of yields in one state.
Section~\ref{sec:transfers} gives a separate transfer argument that does not require an evaluation code.

\section{The yield of a linear code state}\label{sec:rank}

Let $G$ be a $3m$ by $6m$ matrix over $\F$ such that any $3m$ columns are independent.
Write $G_i$ for the columns assigned to laboratory $i$ and use the computational basis of the complex Hilbert spaces, indexed by field elements.
The code state is
$$
    \ket{\Psi_G}=q^{-3m/2}\sum_{u\in\F^{3m}}
        \ket{G_A^tu}_A\ket{G_B^tu}_B\ket{G_C^tu}_C .
$$
Thus the code is linear and all nonzero amplitudes are equal with the same phase.
Any $3m$ coordinates determine $u$.
In a reduction to $j\le3m$ registers the trace over the complement therefore kills every off-diagonal term, and the remaining labels are uniform.
By Schmidt decomposition, for every $j$ the nonzero spectrum consists of $q^{\min(j,6m-j)}$ equal eigenvalues.
The support size $q^{3m}$ is minimal in any product basis by the Schmidt rank on a half cut.

Write $V_i=\im G_i$ and $K_i=\ker G_i^t$ with the ordinary bilinear pairing over $\F$.
Define
\begin{equation}\label{eq:L}
    L=\begin{pmatrix}G_A&0&-G_C\\0&G_B&-G_C\end{pmatrix},
    \qquad s=\dim(V_A\cap V_B\cap V_C),\qquad k=m-s .
\end{equation}
All dimensions and matrix ranks in \eqref{eq:L} are over $\F$.
Write $\GHZ_q=q^{-1/2}\sum_x\ket{x,x,x}$ and denote by $\triangle_q$ the tensor product of one $\Phi_q$ on each of $AB,BC,CA$.

\begin{proposition}\label{prop:form}
    One has $0\le k=\rk L-5m\le m$ and, up to unitaries within the three laboratories,
    \begin{equation}\label{eq:normal}
        \ket{\Psi_G}\simeq \GHZ_q^{\otimes 2s}\otimes\triangle_q^{\otimes k}.
    \end{equation}
\end{proposition}

\begin{proof}
    The kernel of $L$ consists of three representations of one common vector.
    Each representation is unique since the $2m$ columns of each block are independent.
    Thus $\rk L=6m-s$.
    Each $K_i$ has dimension $m$ and the $K_i$ intersect pairwise in zero, since two blocks span the whole space.
    Taking annihilators gives
    $$
        \dim(K_A+K_B+K_C)=3m-s,\qquad
        \dim\big(K_C\cap(K_A+K_B)\big)=s.
    $$
    In particular $s\le m$.

    Choose a basis $a_j+b_j$ of this last intersection, with $a_j\in K_A$, $b_j\in K_B$.
    Both lists are independent because both projections on the intersection are injective.
    Extend each of the three lists to a basis of its kernel.
    The vectors $a_j,b_j$ and the $3k$ new vectors are independent.
    Complete them by another $s$ vectors to a basis of $\F^{3m}$.

    We now have $s$ groups of three coordinates, each coming from $a_j,b_j$ and one completing vector, and $k$ further groups, each coming from one new vector in each kernel.
    The three readouts on the two kinds of groups may be written as
    $$
        \begin{array}{c|ccc}
            & A & B & C\\ \hline
            \text{dependent directions} & (t,x)&(t,y)&(t,x+y)\\
            \text{independent directions} & (y,z)&(x,z)&(x,y).
        \end{array}
    $$
    Indeed in the first row write the vector in the plane as $ya_j-xb_j$.
    The kernels are then the specified lines.
    On the full space two surjections with the same kernel differ by an invertible map of their targets, which permutes the corresponding computational basis.
    Reparametrizing $u$ preserves the uniform superposition, so the state factors over the groups.

    The first row gives a GHZ state on the $t$ registers.
    On the three remaining registers use the Fourier matrix with entries $q^{-1/2}\chi(vx)$ at $A,B$ and its complex conjugate at $C$, where $\chi$ is any nontrivial additive character of $\F$.
    Orthogonality of characters gives
    $$
        q^{-5/2}\sum_{x,y\in\F}\chi\big((v-w)x+(v'-w)y\big)
        = q^{-1/2}\mathbf 1_{\{v=v'=w\}} .
    $$
    This is another GHZ state.
    The second row gives one Bell pair on each edge directly.
\end{proof}

For the disjoint sets of size $2m$ in \eqref{eq:L}, the generic triple intersection is zero.
Indeed the three coordinate subspaces obtained by omitting three different consecutive blocks of $m$ coordinates have zero triple intersection.
Taking bases of those subspaces exhibits a specialization at which the determinant of $L$ is nonzero.
Thus $k=m$ tests the order-three MDS condition for this particular triple of sets.
The full higher order condition in \cite{BGM1,BGM2} involves other triples as well.

\subsection*{Losing a laboratory}
For a density matrix $\sigma$ and a pure target $\ket{\phi}$ we use the squared fidelity $\bra{\phi}\sigma\ket{\phi}$.
The following statement includes the optimality claims needed in Theorem~\ref{thm:fixed}.

\begin{proposition}\label{prop:loss}
    For every code state as above the yield is $k$ and the optimum on $n$ copies is \eqref{eq:fidelity}, including postselection.
    If $\rho_{AB}$ is the reduction after loss of $C$ and $T_B$ denotes partial transpose, then
    \begin{equation}\label{eq:third}
        \|\rho_{AB}^{T_B}\|_1=q^k,\qquad
        \tr\big[(\rho_{AB}^{T_B})^3\big]=q^{-4m-2k}.
    \end{equation}
    The same formulas hold after loss of either other laboratory.
    For arbitrary AME states of these dimensions, the deterministic squared fidelity is at most $\min\{1,q^{mn-\ell}\}$.
\end{proposition}

\begin{proof}
    The unitary at the lost laboratory drops out under the partial trace.
    Each GHZ state leaves a uniform shared classical label.
    Each triangle leaves one Bell pair and two local maximally mixed registers.
    This gives the asserted separable factor and a protocol using only operations at the survivors.

    For the reverse inequality we use the Schmidt number bound of Terhal and Horodecki \cite[Theorem~1 and Lemma~1]{TH}.
    In detail, the input on $n$ copies is a mixture of pure states of Schmidt rank at most $D=q^{nk}$.
    Each fine-grained branch acts by product operators, which cannot increase that rank.
    Discarding a register can be refined into outcomes in a basis.
    Any normalized successful output is therefore still a mixture of vectors of rank at most $D$.
    This property passes to limits by compactness of the convex hull in fixed output dimension.
    A unit vector of Schmidt rank at most $D$ has squared overlap at most $D/q^\ell$ with the target, as seen by projecting the target onto the left Schmidt support of the vector.
    The same bound holds for mixtures.
    Discarding surplus pairs or adjoining $\ket{0,0}$ for each missing pair gives equality in \eqref{eq:fidelity} without postselection.

    The partial transpose of one Bell projector is the swap divided by $q$.
    It has trace norm $q$ and third moment $q^{-2}$.
    Each shared classical label and each local maximally mixed register contributes norm one and third moment $q^{-2}$.
    Multiplication over $2s$ labels and $3k$ factors from the triangles gives \eqref{eq:third}, in agreement with \cite[eq.~(5)]{NW}.

    Finally let $\rho$ be the reduction of an arbitrary AME state after loss of one laboratory.
    Its purity is $q^{-2m}$, so the trace and Hilbert--Schmidt norms satisfy
    $$
        \|\rho^{T_B}\|_1\le q^{2m}\|\rho^{T_B}\|_2
        =q^{2m}\sqrt{\tr(\rho^2)}=q^m .
    $$
    We recall the trace norm argument for logarithmic negativity \cite{VW}.
    Conjugating a trace-preserving LOCC channel on both sides by the input and output partial transposes gives a channel.
    Indeed the product Kraus operators $A_j\otimes B_j$ become $A_j\otimes\overline{B_j}$ and the completeness relation is partially transposed.
    Such a channel contracts the trace norm on Hermitian operators by the positive and negative part decomposition.
    Pairing the transposed output with the transposed target projector, of operator norm $q^{-\ell}$, now bounds the squared fidelity by $q^{mn-\ell}$.
    Here the input trace norms multiply across copies.
    This precludes any asymptotic rate above $m$ with squared fidelity tending to one.
    This last argument requires a deterministic channel.
\end{proof}

\begin{remark}\label{rem:prices}
    Even the ordinary spectral prices at all Euclidean placements agree for the code states considered here, at fixed $q,m$.
    The code is a subgroup of a product of additive groups.
    For its indicator tensor, the Gaussian cut formula \cite[Theorem~A.1]{ATG} determines the price in every compatible ordinary spectral system on a whole Euclidean flat from the placement and the logarithms of the cut ranks.
    These logarithms are $\min(j,6m-j)\log_2 q$ on every $j$-register cut.
    A nonzero normalization can be absorbed in one local map over the complex numbers.
    See also \cite{DiGauss} for finite group codes.
    This observation is independent of the extraction argument.
\end{remark}

\section{Relations among the three vanishing polynomials}\label{sec:relations}

For the evaluation state take the column at $x$ to be
$(1,x,\ldots,x^{3m-1})^t$.
The Vandermonde determinant gives the required independence.
Write $\pairs_b$ for the polynomials of degree less than $b$ over $\F$, with $\deg 0=-\infty$.
In the coefficient space $\pairs_{3m}$ we have
$$
    K_i=f_i\pairs_m.
$$
Because $\dim(K_A+K_B+K_C)=3m-s$, the space of relations \eqref{eq:rel} with all $h_i\in\pairs_m$ has dimension $s$.

Call a triple primitive if its entries have greatest common divisor one, up to a unit.
The degree of a nonzero triple is the largest degree of its entries.
The following observation is useful even at the boundary where two independent shortest relations can occur.

\begin{lemma}\label{lem:minor}
    Let $h$ be a primitive relation of degree $b$ among three pairwise coprime polynomials $f_A,f_B,f_C$ of degree $2m$.
    Every relation $g$ of degree $t$ with $b+t<2m$ is a polynomial multiple of $h$.
    In particular, if $b\le m$, then $h$ has least possible degree.
\end{lemma}

\begin{proof}
    Eliminating $f_C$ between the two relations gives
    $$
        f_B(h_Bg_C-h_Cg_B)=f_A(h_Cg_A-h_Ag_C).
    $$
    Hence $f_A$ divides the minor in parentheses on the left.
    Its degree is less than $2m$, so the minor vanishes.
    Cycling the indices gives all three minors.
    Choose polynomials $u_i$ with $\sum_i u_i h_i=1$.
    Then $g_j=h_j\sum_i u_i g_i$ for each $j$.
    A nonzero polynomial multiple has degree at least $b$, which proves the final assertion by taking $t<b$.
\end{proof}

\begin{proof}[Proof of the degree formula in Theorem~\ref{thm:local}]
    A nonzero relation of degree at most $m$ exists.
    Indeed the linear map $(h_i)\mapsto\sum_i h_i f_i$ from $\pairs_{m+1}^3$ to $\pairs_{3m+1}$ has domain of dimension $3m+3$ and target of dimension $3m+1$.
    Take a shortest nonzero relation $h$ of degree $b$.
    It is primitive, since a common nonconstant factor could be cancelled.

    If $b=m$, the space of relations of degree less than $m$ has dimension zero.
    If $b<m$, Lemma~\ref{lem:minor} identifies that space with the multiples $uh$ for $u\in\pairs_{m-b}$.
    In both cases $s=m-b$.
    By Propositions~\ref{prop:form} and~\ref{prop:loss} the yield is $b$.
    It is zero precisely for a constant relation.
    Since no two of the monic $f_i$ can be proportional, this means that the forms span a pencil, and all three coefficients of a constant relation are nonzero.
\end{proof}

\begin{remark}\label{rem:gap}
    Homogenize each $f_i$ to a binary form of degree $2m$.
    A relation of degree at most $b$ corresponds, by homogenizing all coefficients to degree $b$, to a homogeneous syzygy of total degree $2m+b$.
    Dehomogenization is inverse to this correspondence.
    In the notation of \cite[Definitions~2.1 and 2.3]{Te} the syzygy gap is therefore
    $$
        \delta=6m-2(2m+k)=2(m-k).
    $$
    Thus the gap counts the $q$-dimensional GHZ factors in \eqref{eq:normal}.
    Section~2 of \cite{Te} also gives an alternative route to the dimension count by the two homogeneous generators.
\end{remark}

\subsection*{Changing several labels at once}
For two triples $X,Y$ put $r=d(X,Y)$ and write
$$
    R_i=\prod_{x\in X_i\setminus Y_i}(T-x),\qquad
    N_i=\prod_{x\in Y_i\setminus X_i}(T-x).
$$
Empty products are one.
The old and new vanishing polynomials satisfy $f'_iR_i=f_iN_i$.
In particular $\deg R_i=\deg N_i$ for each $i$.
The transformation below keeps track of common factors even when a label leaves one block and enters another.
Compare the single-form multiplication rules in \cite[Propositions~2.7 and 2.8]{Te}.

\begin{proposition}\label{prop:change}
    Let $h$ be a shortest relation for $X$ and set
    \begin{equation}\label{eq:update}
        H_i=h_i R_i\prod_{j\ne i}N_j,\qquad
        D=\gcd(H_A,H_B,H_C).
    \end{equation}
    Then $|k(Y)-k(X)|\le r$.
    Whenever $k(X)+r-\deg D\le m$, one has
    \begin{equation}\label{eq:change}
        k(Y)=k(X)+r-\deg D .
    \end{equation}
\end{proposition}

\begin{proof}
    We have
    $$
        \sum_i f'_i H_i=\Big(\prod_i N_i\Big)\sum_i f_i h_i=0 .
    $$
    Each nonzero entry gains exactly $r$ in degree.
    The degree formula for the yield gives $k(Y)\le k(X)+r$.
    Interchanging $X,Y$ proves the other inequality.
    Finally $H/D$ is a primitive relation of degree $k(X)+r-\deg D$.
    Lemma~\ref{lem:minor} proves its minimality under the stated condition.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:local}]
    At $k(X)=0$ choose a nonzero constant relation.
    All entries of $h$ are nonzero and the factors in \eqref{eq:update} split over $\F$.
    A root of $N_i$ is neither a root of $R_i$ nor one of any $N_j$ for $j\ne i$.
    Thus it is not a root of $H_i$.
    A point outside the roots of all $N_i$ can be a root of at most one $R_i$.
    Consequently $D=1$ up to a scalar.
    Formula~\eqref{eq:change} gives $k(Y)=r$ for $r\le m$.
\end{proof}

\section{Realizing every yield}\label{sec:construct}

It remains to find an initial pencil and to handle yield one on the fixed set of Theorem~\ref{thm:fixed}.
We start with a construction that allows a spare point.

\begin{proposition}\label{prop:family}
    Suppose $q\ge6m+1$ and either $m\mid(q-1)$ or $m$ is a power of the characteristic of $\F$.
    There is a set of $6m$ evaluation points on which balanced allocations give yield zero and each yield $2,\ldots,m$.
    Replacing one evaluation point by an unused point gives yield one from the initial allocation.
\end{proposition}

\begin{proof}
    Suppose first that $m\mid(q-1)$.
    Let $g$ generate the group of $m$th powers in $\F^*$, of order at least six.
    For $B_j=\{x\in\F^*:x^m=g^j\}$ set
    \begin{equation}\label{eq:blocks}
        X_A=B_0\cup B_1,\quad X_B=B_2\cup B_{-1},\quad
        X_C=B_3\cup B_{-2}.
    \end{equation}
    The six exponents are distinct modulo the order of $g$ and each fibre has $m$ elements.
    The two values of $x^m$ in a pair have product $g$.
    Thus $f_i=T^{2m}-\sigma_iT^m+g$ with $\sigma_i$ the sum of those two values.
    These polynomials lie in the pencil spanned by $T^{2m}+g$ and $T^m$.
    The label zero is unused.

    For the other case write $q=p^d$ and $m=p^a$.
    Choose an additive subspace $U\subset\F$ of size $m$ and put $P_U(T)=\prod_{u\in U}(T-u)$.
    This polynomial is additive.
    Indeed $P_{\{0\}}(T)=T$, and adjoining an independent direction $v$ gives, by multiplication over the cosets,
    $$
        P_{U+\mathbb F_pv}=P_U^p-P_U(v)^{p-1}P_U.
    $$
    The image has $q/m\ge7$ elements and each fibre has $m$ elements.
    Take three disjoint pairs of nonzero image elements with the same sum $c$.
    For odd $p$ use opposite pairs.
    For $p=2$ choose $c\ne0$ in the image and pair $z$ with $z+c$, omitting the pair containing zero.
    The image then has at least eight elements.
    Use the two fibres belonging to each pair as one block.
    The resulting polynomials are $P_U^2-cP_U+\pi_i$ for the three products $\pi_i$.
    They again form a pencil and zero is unused.

    Both initial allocations have yield zero.
    For an even $r$ with $2\le r\le m$, choose $r$ distinct registers alternately from $A$ and $B$.
    For odd $r\ge3$ choose $r-1$ alternately and append one from $C$.
    Move each chosen register to the original owner of the next, cyclically.
    Every register in the cycle changes hands, the block sizes are unchanged, and Theorem~\ref{thm:local} gives yield $r$.
    For yield one replace a single point by zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
    For $q=6m+1$ the blocks in \eqref{eq:blocks} exhaust $\F^*$.
    All yields except possibly one are realized on that set by Proposition~\ref{prop:family}.
    Replace $a\in X_A$ by zero, giving a triple $Y$ of yield one on $\F\setminus\{a\}$.
    Now take the allocation
    $$
        (Y_A-a,\ Y_B-a,\ Y_C-a)
    $$
    on the original registers indexed by $\F^*$.
    Substitution $T\mapsto T+a$ in the vanishing polynomials and in their relations preserves the least degree.
    Equivalently, on identifying $y$ with $y-a$, the change $P(T)\mapsto P(T+a)$ bijects the polynomials of degree less than $3m$ and preserves the entire evaluation superposition.
    This specifies a new assignment for the original state without replacing a physical register.
    Proposition~\ref{prop:loss} gives the fidelity and optimality statements.
\end{proof}

For the opening example, $m=1$ and $g=3$ in $\mathbb F_7$ give the first row of the table.
Taking $a=1$ gives the second.
The third moments in \eqref{eq:third} are $1/2401$ and $1/117649$, respectively.
They can distinguish the allocations even though the ordinary spectra of all reductions agree.

\section{Choosing transfers in a general MDS code}\label{sec:transfers}

For a general matrix $G$ as in Section~\ref{sec:rank} there need not be evaluation labels.
One can still prescribe the directions of the transfers and then select the registers.
We use the original allocation throughout the selection.

\begin{theorem}\label{thm:transfer}
    Start with yield $k$ and put $s=m-k$.
    Prescribe an ordered list of $r\le s$ directed transfers between different laboratories, with as many arrivals as departures at each laboratory.
    There are at least
    $$
        \prod_{u=0}^{r-1}2(s-u)
    $$
    ordered choices of distinct registers, each originally at the prescribed source, for which the new yield is $k+r$.
    No choice can give a larger increase.
    If $k=0$ and all transfers are between just two laboratories, every choice of distinct registers has this effect.
\end{theorem}

\begin{proof}
    Write $g_e$ for column $e$ of $G$ and let
    $$
        c_A=(1,0)^t,\qquad c_B=(0,1)^t,\qquad c_C=(-1,-1)^t.
    $$
    Column $e$ of $L$, indexed in the original physical order, is $c_i\otimes g_e$ if $e$ belongs to $i$.
    A transfer $i\to j$ replaces this column by $c_j\otimes g_e$.
    The rank can increase by at most $r$.

    Let $U=\ker L$ and $W=\ker L^t$, both of dimension $s$.
    For a candidate $e$ for a transfer $i\to j$ consider the two linear forms
    $$
        \alpha_e(u)=u_e\quad(u\in U),\qquad
        \beta_{e,j}(w)=w^t(c_j\otimes g_e)\quad(w\in W).
    $$
    It suffices that the selected $\alpha$'s be independent in $U^*$ and the selected $\beta$'s independent in $W^*$.
    Indeed the first condition makes projection of $U$ onto the selected positions surjective.
    For each selected column there is then a relation expressing it using only unselected columns.
    These remaining columns still span $\im L$.
    The second condition says the new columns are independent modulo $\im L$, since $W$ is its annihilator.
    The rank therefore increases by exactly $r$.

    Fix one direction $i\to j$.
    Among the $2m$ candidates at $i$, any $m$ forms of the first kind span $U^*$.
    A relation vanishing at these $m$ positions represents its common vector using just $m$ columns of $i$ and also using the $2m$ columns of $j$.
    These $3m$ columns are independent, so the common vector and the relation vanish.

    Likewise any $m$ forms of the second kind span $W^*$.
    Write $w=(w_A,w_B)$ and $w_C=-w_A-w_B$.
    Membership in $W$ means $w_h\in K_h$ for $h=A,B,C$, and $\beta_{e,j}(w)=w_j^t g_e$.
    If $m$ such evaluations vanish, $w_j$ annihilates $3m$ independent columns, including all of block $j$.
    Thus $w_j=0$ and the remaining two vectors vanish because their kernels intersect trivially.

    After $u<r$ successful choices, each current span has dimension $u<s$.
    For either family at most $m-s+u$ candidates can lie in that span.
    Otherwise we could take $m-s+u+1$ of them and add $s-u-1$ others to get $m$ forms spanning a space of dimension at most $s-1$.
    Excluding both sets of forbidden candidates leaves at least $2m-2(m-s+u)=2(s-u)$ choices.
    Each previously chosen register at this source is already excluded by its $\alpha$.
    The bound for the next step holds for every admissible prefix, so multiplication gives the stated number of ordered choices.

    Finally suppose $s=m$ and the transfers involve only $A,B$.
    Enlarge the selected positions arbitrarily to $m$ positions in $A\cup B$, using the other block as destination for each added transfer.
    A right kernel vector vanishing there represents the same vector on the remaining columns of $A$ and $B$, which together are $3m$ independent columns.
    Thus the $m$ forms $\alpha$ span.
    On a column from $A$ the evaluation by $w_B$ equals that by $-w_C$, and on a column from $B$ the evaluation by $w_A$ also equals that by $-w_C$.
    Vanishing on the $m$ chosen columns and on $C$ forces $w_C=0$, hence $w=0$.
    The $m$ forms $\beta$ span as well.
    Since both dual spaces have dimension $m$, each of the original sublists is independent.
\end{proof}

In particular, if $s\ge2$, we may prescribe the directions from the cyclic construction in Proposition~\ref{prop:family} and choose $s$ registers to attain the maximum $m$ in the same code state.
When $s=1$ the only balanced list of length at most $s$ is empty.
The theorem gives no conclusion about reaching the maximum in this case.

The counting bound concerns ordered choices.
For example, exchanging two registers in each direction between $A$ and $B$ gives four ordered choices for each resulting allocation when the sequence of directions is fixed.

\subsection*{Verification}
The accompanying Lean file \texttt{E002BellPairs.lean} proves the divisibility and degree argument of Lemma~\ref{lem:minor}, the transport identity in Proposition~\ref{prop:change} and the primitivity argument for a pencil under explicit coprimality hypotheses.
The degree and coprimality hypotheses from the sets of roots, the dimension counts, the selection argument and the quantum statements are outside the formalization.
As a separate check, direct computations of the block rank and the least relation degree agreed on all $90$ and $34\,650$ labelled balanced allocations on the nonzero elements of $\mathbb F_7$ and $\mathbb F_{13}$, respectively.
The counts for yields $0,1$ were $24,66$ in the first case, and those for $0,1,2$ were $48,2232,32370$ in the second.
The proofs do not depend on these computations.

\end{document}